\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Chaotic size dependence with a single stationary ground-state pair},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Ising model, chaotic size dependence, ground states, metastates, computability, arithmetical hierarchy}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25470529}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\sq}{\Lambda_n}
\newcommand{\emp}{K_N}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Chaotic size dependence with a single\\stationary ground-state pair}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
We construct a family of stationary ergodic nearest-neighbor Ising models on the
square lattice in which every stationary joint law of disorder and a
ground-state pair selects the same deterministic pair. The empirical
distribution of the minimizing pairs on consecutive centered odd tori
converges almost surely to the point mass there. In some members of the
family, infinitely many distinct wall positions recur almost surely
when all sizes use the same sample. No algorithm decides almost-sure
local convergence in this correlated family even with exact rational
probabilities for all finite
rational polyhedral tests on the couplings. We also give a frequency
test for nonconvergence under stationary uniqueness in the Gaussian
Edwards--Anderson model. For a separate family of free squares with
a unique minimizing pair, convergence of a designated spin product
is $\Sigma^0_2$-complete. Almost-sure local convergence with one fair
sign per cell and convergence of the empirical distribution in deterministic
squares are both $\Pi^0_3$-complete. These classifications hold on
two-layer slabs with unit signed or absent bonds.
\end{abstract}

\section{Which sizes see a domain wall?}

A bond can have its preferred sign at a fraction of sizes tending to one
and still change sign infinitely often. In a spin system this possibility
raises a geometric question. Can a domain wall keep returning to the
origin when every stationary way of sampling a ground state gives it
zero probability there?

We use spins $\sigma_u\in\{-1,1\}$ and energy
$-\sum_{e=uv}J_e\sigma_u\sigma_v$. A ground configuration in infinite
volume admits no strictly improving finite change. A \emph{pair} is the
orbit $\{\sigma,-\sigma\}$, identified when convenient with its uniform
probability measure. A sequence of pairs converges locally if its
restriction to every finite window is eventually constant modulo a
single simultaneous reversal. Equivalently the uniform measures converge
locally. On a connected lattice one may record the products on the edges,
since their products along paths recover all relative signs.
We call failure of this convergence \emph{chaotic size dependence}.
A stationary joint ground law is a translation-invariant distribution
of the couplings and a ground pair with the prescribed disorder marginal.

Let $\sq=[-n,n]^2\cap\Z^2$, $L=2n+1$, $n\ge1$. On the torus use the
eastward and northward bonds with tails in $\sq$ from one infinite
sample $J$. Only their heads wrap around. Write $X_n$ for the minimizing
pair and use any fixed extension to the infinite lattice respecting
reversal, for instance periodic repetition. The empirical distribution
over \emph{all consecutive radii} is
\[
 \emp=\frac1N\sum_{n=1}^N\delta_{X_n}.
\]
We use weak convergence on this compact space of pairs. Fixed-window
observations eventually ignore the extension. In particular $\emp$
records a distribution on states, distinct from the average spin measure.

\begin{theorem}[Rare walls]\label{thm:walls}
From a blank-tape machine $M$ one can effectively specify a stationary
ergodic law of bounded nearest-neighbor couplings on $\Z^2$ with
magnitudes bounded away from zero. Every finite marginal has a density
and a finite rational mixture representation by rational affine maps of
independent uniform variables. Probabilities of finite rational
polyhedral events are computable exactly as rationals.
\begin{enumerate}
\item Almost surely every odd torus above has one minimizing pair.
The unique stationary joint ground law selects the pair $X_*$ of
$\sigma_{x,y}=(-1)^x$. Almost surely $\emp\Rightarrow\delta_{X_*}$.
\item If $M$ halts, $X_n\to X_*$ almost surely. If $M$ runs forever,
almost surely $X_n$ fails to converge and infinitely many distinct
single-wall ground pairs occur as local subsequential limits.
\item On each prescribed deterministic subsequence with
$\sum_j (2n_j+1)^{-1}<\infty$, $X_{n_j}\to X_*$ almost surely in
either case.
\end{enumerate}
Thus almost-sure full-sequence convergence is undecidable on this family.
\end{theorem}

The distinction between following states and sampling them by frequency
is central to the metastate approach of Newman and Stein
\cite[discussion around (22)]{NS}. Van Enter, Neto\v{c}n\'y and
Schaap \cite[p.~147, after (4)]{ENS} discuss null recurrence outside
the support of the empirical metastate under random boundary conditions.
Here the recurrent limits are distinct even modulo reversal, and the
stationary law and the empirical limit both select one pair. Odd
horizontal cycles force a wall. Every optimal wall is a straight
column with cost equal to a linear drift plus a bounded error.
If the minimum drift
has a positive density of ties, the errors at the two ends of the
columns choose a fresh winner at each radius. The chance of seeing a
particular eligible column is of order $1/L$. If the infimum of the
drifts is unattained, every fixed column eventually loses. The two
regimes encode the halting test through correlations that a finite
window can inspect only up to its own height.

The disorder in Theorem~\ref{thm:walls} is correlated. For iid Gaussian
bonds we prove a different implication in Section~\ref{sec:gauss}.
A stationary conditional law that gives more than one pair forces
almost-sure local nonconvergence on each prescribed subsequence.
A point mass gives convergence in probability and an almost surely
convergent subsequence. We do not decide which case holds.

\subsection*{Free squares and the complexity of convergence}

Our second construction uses a nonempty finite cell of spins repeated
on $\Z^2$, with integer pair couplings within cells and between
side-neighbor cells. Free squares consist of the cells in $\sq$ and all
their mutual interactions. There are no added boundary terms. In the
random version one intracell coupling per cell has fixed magnitude
and an independent fair sign. The same infinite array is used at every
radius. We consider descriptions promised to have one minimizing pair
in every square, for every assignment of the signs. A designated product
is read at the center. We continue to write $X_n$ and $\emp$ for the
pairs and their empirical distribution.

Completeness is under computable many-one reductions. For a promise,
the upper test must agree on that domain and the reductions must always
land in it. Quantifiers range over nonnegative integers with a decidable
matrix. Thus $\Sigma^0_2$ uses $\exists\forall$, its complement
$\Pi^0_2$ uses $\forall\exists$, and $\Pi^0_3$ uses
$\forall\exists\forall$. The cell description varies with the input.

\goodbreak
\begin{theorem}[Free squares]\label{thm:degrees}
Under the above promise the following assertions hold.
\begin{enumerate}
\item In deterministic squares, convergence of a designated product
is $\Sigma^0_2$-complete and its failure is $\Pi^0_2$-complete.
Full local convergence is $\Sigma^0_2$-hard. The reductions can ensure
that $\emp$ always converges to a point mass.
\item With random signs, almost-sure convergence of a designated product
and almost-sure full local convergence are each $\Pi^0_3$-complete.
In the reductions $\emp$ almost surely converges to a point mass.
\item In deterministic squares, convergence of $\emp$ is
$\Pi^0_3$-complete, even on a family with exactly two local
subsequential limits, each approached along radii of lower density
at least $1/3$. When empirical convergence fails in this family,
the empirical limits form a nontrivial closed interval of mixtures.
\end{enumerate}
All three assertions hold also for free squares of whole periodic
cells in $\Z^2\times\{0,1\}$ with nearest-neighbor couplings in
$\{-1,0,1\}$ and a designated nearest-neighbor product. The random
version needs just one independent fair bond per cell.
\end{theorem}

The construction records the output of a computation after exactly
$n$ transitions. Computation histories on open squares occur in
Cubitt, P\'erez-Garc\'ia and Wolf \cite[Lemma~8]{CPW} and Bausch
et al.\ \cite[Fig.~4]{Bausch}. Gottesman and Irani
\cite[Section~4.2, Theorem~4.3]{GI} use weighted tilings to force
corner conditions on free squares. For our purposes the starting point
must stay fixed as the box grows. Two diagonals place the head at the
origin and one diagonal supplies a common input tape. All local data
then stabilize apart from a bit copied from the top row. This gives
the first two classifications in Section~\ref{sec:free}.

Boyer et al.\ \cite[Theorem~6.2]{Boyer} study the complexity of
convergence of distributions under cellular automaton dynamics.
Here every intermediate computation step contributes one ground pair
to the empirical distribution. Section~\ref{sec:frequency} controls
the resulting frequencies even partway through a computation. Finally,
two levels already occur in Barahona's finite Ising complexity
construction \cite[Section~4.2, Lemmas~1--2]{Barahona}.
Section~\ref{sec:slab}
gives a fixed periodic layout that preserves every minimizing assignment
bijectively under free truncation.

\section{The odd torus}\label{sec:odd}

\subsection{The disorder and its finite laws}

Number machine steps from one. Let $\delta=1/32$. Vertical couplings
are independent uniforms on $[1,2]$. Independently take iid
$U_{x,y}$ uniform on $[0,1]$ and set the horizontal coupling out of
$(x,y)$ to
\begin{equation}\label{eq:wall}
 J_{x,y}=-\big[1+\delta(U_{x,y+1}-U_{x,y}+B_{x,y})\big].
\end{equation}
The columns of $B$ are iid and independent of all these uniforms.
A column has type zero with probability $1/2$ and type $k\ge1$ with
probability $k2^{-k}/4$, since $\sum_{k\ge1}k2^{-k}=2$.
Type zero gives the zero column. For type $k\ge1$, draw independently
a uniform $A$ in $[0,1]$, a uniform residue $a$ modulo $k$ and a fair
bit. At rows $a+jk$, $j\in\Z$, put alternating pulses $+2,-A$, with
the bit choosing the pulse at $j=0$. Elsewhere put zero.
If $M$ first halts at step $k$, use the pulse at $j=0$ for every $j$
instead. This choice takes at most $k$ steps of simulation.

Vertical translation permutes the residue and possibly exchanges the
two alternating phases, preserving the law. Independence of the whole
column data gives horizontal ergodicity, hence ergodicity for lattice
translations. The horizontal magnitudes lie in $[1-2\delta,1+3\delta]$.
In particular the horizontal bond on the top row uses $U_{x,n+1}$
in~\eqref{eq:wall}, even on the torus.

Suppose a column is queried at $q$ distinct horizontal tails spanning
$D$ rows from minimum to maximum, measured by their difference.
Types $k>D$ place at most one pulse there. Their total probability and
their contribution to a pulse at each specified tail are respectively
\[
 \sum_{k>D}\frac{k2^{-k}}4=\frac{(D+2)2^{-D}}4,\qquad
 \sum_{k>D}\frac{2^{-k}}4=\frac{2^{-D}}4 .
\]
The pulse has the same fair mixture of values in both rules. The
remaining mass $(D+2-q)2^{-D}/4$ has no observed pulse. Smaller types
can be enumerated after $D$ simulation steps. Combining columns and
retaining each shared uniform once gives the claimed finite mixture.

Conditional on $B$, the rows of the linear map taking the $U$'s to
the queried differences are linearly independent. They are incidence vectors
of a forest of paths, as one sees by successively removing leaves.
This proves absolute continuity, including the independent vertical
coordinates. In each mixture component rational linear tests pull back
to rational polyhedra in a unit cube. Triangulation gives rational
volumes, with strict inequalities handled by discarding proper equality
faces and checking constant comparisons directly.

\subsection{A straight wall is optimal}

Write $b_x$ for the period mean of $B$ in column $x$. It is zero on
type zero, $(2-A)/(2k)$ for alternating pulses, and $c/k$ for a
constant pulse $c$. For any consecutive interval $I$ of $h$ rows,
\begin{equation}\label{eq:drift}
 \left|\sum_{y\in I}|J_{x,y}|-h(1+\delta b_x)\right|\le5\delta.
\end{equation}
Indeed the $U$ differences telescope with error at most one before
scaling. After complete alternating periods of sum $2-A$ are removed,
the remaining pulse sum lies in $[-1,2]$ and the predicted contribution
of the mean lies in $[0,2]$. For constant pulses the discrepancy is at
most $|c|$. This proves the bound with room to spare.

Call a bond defective if its spin product differs from the sign of
its coupling. Up to an additive constant the energy is twice the sum
of the defective magnitudes. Put $m=\min_{|x|\le n}(1+\delta b_x)$.
Each odd row needs an odd number of horizontal defects, since the
products around the cycle multiply to one. A single defect in a chosen
column determines the row up to reversal. Repeat this row vertically,
choosing a column attaining $m$, for a total defect cost at most
$Lm+5\delta$.

With $r$ vertical defects there are at most $r+1$ runs of equal
consecutive rows in linear order. Each run has a common defective
horizontal column. Counting just one such column per run and using
\eqref{eq:drift} gives cost at least
\[
 Lm-5\delta(r+1)+r.
\]
For $r\ge1$ this exceeds the competitor's cost by at least
$1-15\delta>0$. Thus all rows coincide. Extra defective columns can
only increase cost, as any one can be kept alone. The winner minimizes
the actual column sum. Given $B$, these sums have independent continuous
endpoint terms $\delta(U_{x,n+1}-U_{x,-n})$, so ties are null
simultaneously over all radii.

\subsection{Recurrence and escape}

If the machine never halts, almost surely every sufficiently large box
contains type zero and no type larger than $D_L=\lfloor\sqrt L\rfloor$.
Indeed the exceptional probabilities are bounded by
\[
 2^{-L}+L(D_L+2)2^{-D_L}/4,
\]
summable over $n$. Every positive type in such a box has cost at least
$L+\delta\sqrt L/2-5\delta$, whereas type zero costs at most $L+\delta$.
Eventually the true winner therefore coincides with the winner chosen
from type zero alone.

Condition on all types. If there are $N_n$ zero columns in the box,
the restricted winner is uniform on these columns when $N_n>0$.
These choices are independent across radii because the pairs of endpoint
rows $(-n,n+1)$ are disjoint. For almost every sequence of types,
$N_n/L\to1/2$. Once a fixed zero column is included its winning
probabilities $1/N_n$ are at least $1/L$, so it wins infinitely often
by the second Borel--Cantelli lemma. Its frequency nevertheless tends to
zero. The centered indicators obey the strong law for independent
variables since their variances divided by $n^2$ are summable, and the
expectations tend to zero. On a prescribed subsequence with summable
reciprocals the probabilities are eventually at most $4/L$, so the
first Borel--Cantelli lemma gives only finitely many wins there.

These conclusions hold for all columns simultaneously and transfer by
eventual agreement to the true winners. There are infinitely many zero
columns almost surely. When two distinct ones win in turn, a horizontal
product in the first column takes different values, ruling out local
convergence. Each fixed connected window sees only finitely many
possible wall positions and hence sees a defect at frequency zero.
Enclosing any finite set in such a window proves both empirical
convergence to $\delta_{X_*}$ and ordinary convergence to $X_*$
along the specified sparse subsequence.

If the machine first halts at $K$, the infimum of the $b_x$ is
$-1/K$ almost surely and no column attains it. For every rational
$\epsilon\in(0,1)$, type $K$ with negative pulse and $A>1-\epsilon$
has positive probability, while $A=1$ has probability zero. For
each fixed $x$ choose a fixed $z$ with $b_z<b_x$. Once both are
included and $L(b_x-b_z)>10$, \eqref{eq:drift} makes $z$ cheaper.
Thus the wall eventually leaves each finite window.

\subsection{Stationary sampling}

On the plane $X_*$ satisfies every bond. Multiplication by $(-1)^x$
makes all couplings ferromagnetic. We use the perimeter comparison
of Wehr and Wasielak \cite[Theorem~1, (8)--(13)]{WW} for iid
ferromagnets, giving the argument here since the uniform bounds
allow correlated disorder. In a ground configuration
replace the spins in a square of side $s$ by this pattern. Each repaired
interior defect saves at least twice the minimum magnitude, and each
edge leaving the square costs at most twice the maximum magnitude.
Stability bounds the number of interior defects by a constant times $s$.
Under a stationary joint law its expectation is $s(s-1)$ times the
sum of the two directional defect probabilities. Both vanish, so
countability and connectedness force $X_*$. This pair itself gives a
stationary joint law.

For every recurrent column, the winning radii converge locally to the
plane pair having exactly that straight wall. Any prescribed finite
change and its incident edges eventually lie strictly inside the box
with their original couplings. Finite optimality therefore passes to
the limit, proving that these pairs too are ground pairs. The distinction
between stationary sampling and all ground pairs is essential. Since
an algorithm for full convergence would now decide blank-tape halting,
this completes the proof of Theorem~\ref{thm:walls}.

\section{A frequency test for Gaussian bonds}\label{sec:gauss}

Take iid standard Gaussian nearest-neighbor couplings on $\Z^d$,
$d\ge2$, and centered odd periodic cubes with the same outgoing-bond
convention. Distinct pairs give different edge products, so equality
of two scores restricts the disorder to a proper hyperplane. Thus
the finite minimizing pairs $X_n$ are almost surely unique and
measurable in $J$. By \cite[Theorem~1]{Pei} the stationary joint law
of disorder and one ground spin sample is unique. The Gaussian density
is even and log-concave as required there. A stationary pair law lifts
to such a spin law by a fair choice of orientation. Consequently there
is a unique stationary joint pair law, which we write as
$\Prob(dJ)\kappa_J(dX)$. This uniqueness leaves open whether
$\kappa_J$ itself is a point mass.

\begin{proposition}\label{prop:test}
For each prescribed increasing deterministic sequence $(n_j)$, almost
surely, simultaneously for every pair cylinder $C$,
\[
 \liminf_{N\to\infty}F_N(C)\le\kappa_J(C)\le
 \limsup_{N\to\infty}F_N(C),\qquad
 F_N(C)=\frac1N\sum_{j=1}^N\ind_{\{X_{n_j}\in C\}}.
\]
If $\kappa_J$ is non-Dirac with positive probability, then on each
such sequence almost surely some bond takes both product signs with
positive upper frequencies. If $\kappa_J=\delta_{X(J)}$ almost surely,
then $X_n\to X(J)$ locally in probability and along a deterministic
subsequence almost surely.
\end{proposition}

\begin{proof}
The joint laws of $(J,X_n)$ are tight by the fixed first marginal and
compactness of the second space. Any local weak limit is stationary.
Indeed any finite list of coordinates and its fixed translate eventually
lie in the interior, where their joint laws are related by torus
translation because the imported bonds are iid and the optimizer
is unique. For each finite spin flip the condition that its energy
increment be nonnegative is closed in the joint coordinates and holds
for all sufficiently large boxes. Countability puts the limit on
ground pairs. Stationary uniqueness now identifies every limit.

For each disorder event $H$ this gives
\[
 \E[\ind_H\ind_{\{X_n\in C\}}]\longrightarrow \E[\ind_H\kappa_J(C)].
\]
Indeed $C$ is clopen and bounded continuous functions approximate
$\ind_H$ in $L^1(\Prob)$ uniformly for this calculation since the
disorder marginal stays fixed. Average on the chosen sequence and
apply reverse Fatou to obtain
$\E[\ind_H\limsup_N F_N(C)]\ge\E[\ind_H\kappa_J(C)]$.
The event that this pointwise inequality fails is itself a permissible
$H$. This proves the upper-frequency bound. Apply it to $C^c$ for
the other bound, then take a countable intersection.

Disintegration gives covariance almost surely under all lattice
translations, so non-Diracness is a zero-one event by ergodicity.
A non-Dirac law has some bond with plus probability $p$ strictly
between zero and one, since countably many deterministic products
would fix a pair. The two upper frequencies are at least $p$ and
$1-p$. The bond can depend on the sample, and the null set can
depend on the sequence.

In the Dirac case take $H$ to specify one selected sign and $C$ to
specify its opposite on the same bond. Both disagreement probabilities
tend to zero. Finite unions prove local convergence in probability.
Choose increasing deterministic indices with disagreement probability
at most $2^{-j}$ on the $j$th member of an increasing exhaustion by
windows. Borel--Cantelli proves the subsequence claim.
\end{proof}

The argument gives no summability bound along the full sequence.
Theorem~\ref{thm:walls} illustrates what such a gap can allow for
correlated disorder. Its imported bonds need not have translation-invariant
law on the torus. The proof of stationary selection there used the
plane directly.

\section{One computation observed at every radius}\label{sec:free}

We turn to the free squares of Theorem~\ref{thm:degrees}. For a
one-tape deterministic machine on a two-way blank tape, attach an output
bit to each control state and keep a halted head fixed with its bit.
The optional read-only input track supplies one sign at the old
head position at each step. Denote by $b_n$ the bit after $n$
transitions, counting all bookkeeping steps.

\begin{lemma}[Centered computation]\label{lem:machine}
There is an effective periodic integer Ising cell with one minimizing
pair on each free square, for every input assignment, and gap at least
one to any other configuration. A fixed pair of spins $r,t$ in each
cell has $(1+rt)/2=b_n$ throughout $\sq$ in the minimizer. In the
random version the input at position $x$ is $\xi_{(x,x)}$, where
$\xi_i$ is the sign of the sole random coupling in cell $i$.
For each fixed realization and window, the restriction of $X_n$ is
eventually a fixed function of $b_n$.
\end{lemma}

\begin{proof}
We first specify finite labels, with unit penalties for disallowed
labels and adjacent pairs. They will be represented by relative spins.

\paragraph{Finding the center.}
For each cardinal direction store a flag for a missing neighbor.
An edge in that direction forces the flag to zero. At the side force
it to one. To implement any side test $h$ on the label, put $h$ at
every cell and subtract the same $h$ at the source of every edge going
in the specified direction. Free truncation leaves exactly the
intended side contributions. The flags are therefore unique, including
when opposite sides coincide.

Seed a bit at the southwest corner and otherwise copy the bit of
the southwest neighbor, with zero for a missing source. Each cell
stores the bit just to its west, or zero on the west side. The cell
above reads this relay to implement diagonal copying using only
side adjacency. On the bottom row use zero except at the seed.
Reflection gives the other diagonal from the southeast corner.
The two indicators mark $x=y$ and $x=-y$, meeting only at the origin.
If signs are used, pin a local sign label at each cell to its input
sign. A second sign is constant vertically and equals the pinned
sign on $x=y$. Thus every column carries exactly the prescribed tape
entry, unchanged under centered enlargement.

\paragraph{The time coordinate.}
A row stores tape symbols, with the control state attached to the
symbol under the head. Start the bottom row blank without a head.
At the intersection of the diagonals override every initialization or
update by the starting head on blank tape, even for a singleton.
Otherwise the row above is obtained by a radius-one update. To check
it, store copies of the two neighboring symbols with any head data
and the corresponding input entries. Check these horizontally, using
blank symbols and a fixed default input beyond the sides. A vertical
edge now checks the upper center from the lower triple. The old head
writes at its site, and its transition determines which site receives
the new head. All data needed for this decision, including the input
at the old head, are in the triple. Complete the rule arbitrarily on
unreachable triples and keep head-free blank rows blank.

Induction gives blank rows below the origin and the intended run
from row zero to row $n$. At time $j<n$ the head has distance at
most $j$ from the center, so no transition needs an external input.
Enforce equality of a further bit along all cell edges. A top-side
test at a head requires this bit to equal its output. The single
top head determines the common bit. Every label is now forced.
In a fixed window, the geometry, the input and all finite-time
computation data including the copies eventually stay fixed. The
common bit is the only remaining dependence on $n$.

\paragraph{Pair interactions.}
Put a reference spin $r_i$ in each cell and represent each binary
coordinate by $x=(1+r_i s)/2$ with a separate spin $s$. Use indicators
$x_{i,\ell}$ for the labels and the penalty
$(\sum_\ell x_{i,\ell}-1)^2$. Encode unary and edge tables linearly
and bilinearly in the indicators. Keep side subtractions identical
as linear polynomials even on invalid indicator vectors. Match a
dedicated output coordinate to its label by summing each indicator
times the mismatch with that label's output. This supplies the spin $t$
in the statement.

For input use the full Cartesian product of the local sign with the
other tracks. Enforce compatibility by penalties, leaving equally many
labels for both signs. With $a_\ell$ the sign of label $\ell$ and $u_i$
a dedicated spin, add
\[
 \sum_\ell x_{i,\ell}\frac{1-a_\ell r_i u_i}{2}
\]
and, after the scaling below, the pin $1-\xi_i r_i u_i$.
This is half the scaled mismatch penalty $2(1-\xi_i r_i u_i)$.
Halving this term preserves its zero set and all penalties can be
met together. In the expanded label mismatch the
coefficient of $r_i u_i$ vanishes because $\sum_\ell a_\ell=0$.
No other table uses $u_i$. The random bond thus has magnitude one.

For each edge of cells $i,j$ let $P_{ij}$ be its polynomial including
all subtractions. Before expansion replace it by
$r_i r_j(P_{ij}-D)$ with an integer $D$ exceeding every absolute
edge value on all binary vectors, valid or otherwise. Scale all
these terms and onsite polynomials by four, then include the input
pin just described. For example,
\[
 4r_i r_j x_{i,a}x_{j,b}=
 r_i r_j+s_{i,a}r_j+r_i s_{j,b}+s_{i,a}s_{j,b}.
\]
Even a single endpoint term or a constant on that edge expands into
crossing products. Hence removing the interaction at a free side
removes its entire subtraction. Onsite quadratics reduce to constants
and pair terms by $r_i^2=1$. All coefficients are integers.

At fixed relative coordinates simultaneous reference alignment strictly
improves each previously misaligned edge and changes no onsite term.
On the connected square this leaves only the two common orientations.
With aligned references, after removing constants the side cancellations
are exact and all remaining penalties are nonnegative even on invalid
vectors. Their unique relative zero is the legal labeling with its
matched coordinates. Integer energies give the gap. The local dependence
proved for labels passes to the spins modulo reversal.
\end{proof}

\subsection{Tail tests and sparse changes}

For a designated binary observable the deterministic convergence test
is $\exists N\,\forall n\ge N\ (b_n=b_N)$, decidable inside the
quantifiers by finite enumeration. For a random window $W$ let
$A_{N,m}(W)$ denote a change in the restricted pair among radii
$N,\ldots,m$, taking $N$ large enough to contain $W$. Compute its
rational probability by enumerating the signs in the largest square
\emph{once} for all these radii. Almost-sure local convergence is
equivalent to
\[
 \forall j,k\ge1\quad\exists N\ge j\quad\forall m\ge N\qquad
 \Prob(A_{N,m}(\Lambda_j))<2^{-k},
\]
using the exhaustion by centered squares.
Indeed these events increase in $m$ to a tail change after $N$,
and the latter decrease in $N$ to failure of stabilization. The
display gives a limiting bound $\le2^{-k}$ at the chosen $N$,
and a null failure event conversely allows strict bounds. The same
test works for one product.

For hardness take any decidable predicate $R(e,k,u,v)$, with $e$
the instance code. Put
\begin{equation}\label{eq:witness}
 m(k,s)=\min\big(\{u\le s:\ \forall v\le s\ R(e,k,u,v)\}
                    \cup\{s+1\}\big).
\end{equation}
At fixed $k$ the sequence is nondecreasing, since each rejected
candidate stays rejected. It stabilizes exactly if a witness for
$\exists u\,\forall v\,R(e,k,u,v)$ exists. A true witness eventually
bounds the sequence, and a stable minimum must pass every test.

For one fixed row $k$ emit a one-step pulse on each change of
$m(k,s)$, keeping the output zero throughout the computation and
for at least $s+1$ extra transitions after stage $s$. A tagged
control state entered once on a change and left immediately implements
the pulse. A unary scan implements the delay. This realizes any
$\Sigma^0_2$ test for convergence and by complementation any
$\Pi^0_2$ test for failure. By Lemma~\ref{lem:machine} whole pairs
converge exactly when the bit does on these instances.

For random input choose $k$ as the length of the initial run of plus
signs starting at position zero and proceeding right. The machine
counts them on a work track before starting the row test.
Every finite $k$ occurs with probability $2^{-k-1}$ and the infinite
prefix is null. Almost-sure convergence is therefore equivalent to
$\forall k\,\exists u\,\forall v\,R(e,k,u,v)$. A failed row need
only give failure on a positive-probability event. This proves the
two random lower bounds.

If there have been $q$ pulses by time $N$, at least
$1+2+\cdots+(q-1)$ intervening delay steps have elapsed. Thus there
are $O(\sqrt N+1)$ pulses regardless of the work in the stage tests.
Along zeros the pairs converge locally by Lemma~\ref{lem:machine},
and the exceptional frequency vanishes. This proves the point-mass
claims of parts 1 and 2 of Theorem~\ref{thm:degrees}. We assert only
the lower bound in part 1 for the full local problem on the general
promise domain.

\section{Empirical limits on consecutive radii}\label{sec:frequency}

For Lemma~\ref{lem:machine} let $X^i$ denote the local limit along
the occurrences of $b_n=i$ if these recur, and use any placeholder
otherwise. Put $p_N=N^{-1}\sum_{n=1}^N b_n$. Then
\begin{equation}\label{eq:emp}
 \emp-\big((1-p_N)\delta_{X^0}+p_N\delta_{X^1}\big)\longrightarrow0
\end{equation}
against every continuous test $f$. Indeed $f(X_n)-f(X^{b_n})\to0$
on each recurring class, hence also in mean over consecutive radii.
Conversely, the mean of the central output under $\emp$ equals $p_N$.
The empirical distribution converges exactly when the frequency does.
When both classes recur the two limits differ at the central product
and exhaust the subsequential limits, since this product must stabilize
on any convergent subsequence. Each such limit is a ground pair by the
finite-change argument of Section~\ref{sec:odd}. These conclusions
concern the selected centered squares. They impose no spatial
stationarity on the empirical law.

Downey, Jockusch and Schupp \cite[Lemma~5.3 and Corollary~5.5]{DJS}
realize lower and upper densities by computable sets. Computing one
membership decision can take arbitrarily many steps. In our application
each of those steps occupies its own radius, so the output during the
computation matters.

\begin{lemma}[Frequencies in machine time]\label{lem:clock}
Given a program generating a total computable sequence of rationals
$q_s\in[0,1]$, one can effectively construct a one-tape machine for
which the frequencies $p_N$ after $N$ transitions have cluster set
$[\liminf_s q_s,\limsup_s q_s]$. Both bits can be required to recur.
\end{lemma}

\begin{proof}
Arrange that complete binary numerator-denominator pairs are signaled
at distinct steps $1\le c_0<c_1<\cdots$ of a fixed generator.
At stage $t\ge1$ simulate its first $t$ transitions from scratch and
take $r_t$ to be the latest complete rational, defaulting to zero.
For $c_s\le t<c_{s+1}$ we have $r_t=q_s$, so this repetition preserves
both endpoints. Only $O(t)$ cells are used by the simulated generator.
A unary time track, repeated sweeps to save completed outputs, binary
long division to compute $a_t=\lfloor tr_t\rfloor$, and conversion of
this bounded quotient to unary all cost polynomially many one-tape
steps in $t$. Separate tracks store the stage number and scratch data.

Place a zeroed $t^2$-bit counter to the left of a delimiter with
least significant bit nearest the delimiter. To its right put a strip
of $a_t$ ones followed by $t-a_t$ zeros and an end marker.
Scan the strip out and back, increment the counter, return and repeat
until overflow. Tag each destination control state with the bit just
scanned, ignoring the tag on the next transition. Turn around on the
marker and leave the strip at the delimiter, so each cell is scanned
exactly once each way. A cycle gives $2a_t$ ones in $2t$ strip steps.
Other steps give zero, apart from an optional isolated one and zero
inserted at setup to ensure recurrence.

There are exactly $2^{t^2}$ cycles. On increment $j$ the number of
trailing ones is the exponent $v_2(j)$ of two in $j$, including
the final overflow. The carry and return take $O(1+v_2(j))$ steps.
For every $J$ completed cycles the total overhead is $O(J)$ since
\[
 \sum_{j\le J}v_2(j)=\sum_{i\ge1}\lfloor J/2^i\rfloor\le J.
\]
One unfinished cycle costs at most $O(t^2+t)$. Including preparation
and cleanup, there is a polynomial $P$ such that every stage prefix
of length $\ell$ with $J$ full cycles has
$\ell=2tJ+h+u$, where $0\le h\le CJ$ counts completed overhead and
$0\le u\le P(t)$ counts the other steps. Its number $Y$ of ones obeys
\[
 |Y-\ell r_t|\le 2J|a_t-tr_t|+h+u
 \le (2+C)\ell/(2t)+P(t).
\]
Write $L_t$ for stage length and $T_t=\sum_{i\le t}L_i$.
Then $L_t=(2t+O(1))2^{t^2}+O(P(t))$ and
$T_{t-1}/L_t=O(t2^{-2t+1})$, bounding each earlier length by
$O(t2^{(t-1)^2})$. Thus $p_{T_t}=r_t+o(1)$. For intermediate times,
\[
 p_{T_{t-1}+\ell}=
 \frac{T_{t-1}p_{T_{t-1}}+\ell r_t}{T_{t-1}+\ell}
 +O\left(\frac1t+\frac{P(t)}{T_{t-1}}\right).
\]
The error tends uniformly to zero. The endpoints are therefore attained
along subsequences of stage ends and cannot be exceeded in the limit
by prefixes. Since $|p_{N+1}-p_N|\le1/(N+1)$, every value strictly
between them is approached during arbitrarily late crossings.
\end{proof}

\subsection{Two persistent limits}

For an arbitrary $\Pi^0_3$ predicate
$\forall k\,\exists u\,\forall v\,R(e,k,u,v)$ use~\eqref{eq:witness}
in every row. At stage $s\ge1$ take $k_s$ to be the least $k\le s$
with $m(k,s)\ne m(k,s-1)$, or $\infty$ if none. Start with
$q_0=q_1=1/3$ and set
\[
 q_{2s}=\frac13,\qquad q_{2s+1}=\frac13+\frac{2^{-k_s}}3,
 \qquad 2^{-\infty}=0.
\]
These rational terms are computable. If every row stabilizes then
$k_s\to\infty$, as any fixed initial segment eventually stops changing.
Otherwise the least failing row $k_*$ changes infinitely often after
all earlier rows have stopped. The lower endpoint is always $1/3$.
The upper endpoint is $1/3$ on success and $1/3+2^{-k_*}/3$ on
failure. Lemmas~\ref{lem:clock} and~\ref{lem:machine} realize these
endpoints. Both bits occur with lower density at least $1/3$ because
$\liminf p_N=1/3$ and $1-\limsup p_N\ge1/3$.
Equation~\eqref{eq:emp} gives precisely the asserted interval of
empirical limits and proves hardness.

For the upper bound, enumerate cylinders $C_j$ specifying restrictions
of pairs to finite windows. Use a fixed computable extension for the
finite states. The numbers $\emp(C_j)$ are rational and computable by
finite minimization. The test
\[
 \forall j,d\quad\exists M\quad\forall s,t\ge M\qquad
 |K_s(C_j)-K_t(C_j)|\le2^{-d}
\]
is equivalent to weak convergence by compactness and determination
of a law by its cylinders. Equivalently, if states are represented as
probability measures, one may use products of finitely many cylinder
evaluations of the measures. Their linear span is a unital separating
algebra, dense by Stone--Weierstrass. This latter test also gives
$\Pi^0_3$ membership for empirical laws of general uniformly computable
rational finite-volume states over a fixed finite alphabet with total
effective boundary and selection prescriptions. This proves part 3
of Theorem~\ref{thm:degrees} for the cell model.

\begin{proposition}\label{prop:weight}
In the deterministic computation family with both output classes
recurring, the possible limiting weights on $X^1$ are exactly the
limits in $[0,1]$ of computable rational sequences. A convergent
empirical law can have a weight computing the halting set.
\end{proposition}
\begin{proof}
Necessity follows from computability of $p_N$. Clip the approximants
to $[0,1]$ and apply Lemma~\ref{lem:clock} with the setup pulses for
sufficiency. In particular use
\[
 q_s=\frac13+\sum_{\substack{0\le j\le s\\
          M_j\text{ halts within }s\text{ steps}}}4^{-j-1}
\]
for an effective enumeration of blank-tape machines. The limit lies
in $[1/3,2/3]$. After subtraction of $1/3$ and earlier decoded terms,
the remainder is at least $w_j=4^{-j-1}$ if $M_j$ halts and at most
$w_j/3$ otherwise, by summing the entire later tail. Accuracy $w_j/6$
distinguishes these cases. The weight is identified by the observed
product alone.
\end{proof}

\section{Two layers with unit interactions}\label{sec:slab}

\begin{theorem}[Preserving every minimizer]\label{thm:layout}
Any periodic integer cell system as above, allowing finitely many
possible values for each coupling, admits an effective periodic
nearest-neighbor layout on $\Z^2\times\{0,1\}$ with couplings
$0,\pm1$. Each logical cell occupies a $B\times B\times2$ block.
For every sample, copying logical spins gives a bijection on ground
configurations for every finite free union of whole cells, and also
on infinite-volume ground configurations. It commutes with reversal
and preserves local convergence in both directions. A designated
within-cell or adjacent-cell product can be read on a positive unit
bond. One random unit bond per cell requires only one random physical
bond there.
\end{theorem}

\begin{proof}
Reserve one unit interaction slot per unit of maximum magnitude of
each logical coupling. For the actual value use that many units of
its sign in absolute value and zero out the unused slots. To read a
specified product add two slots of opposite sign for it before counting
incidences. They cancel on copies.

\paragraph{Routing the interactions.}
For a spin with $k$ incident slots put a rectangular ferromagnetic
grid in layer zero with $k+1$ rows and at least $\max(1,2k)$ columns.
Each incidence gets a terminal with two ferromagnetic paths to
distinct columns on the top row. All $2k$ columns are distinct. Paths
have disjoint interiors, avoiding grids and other terminals. Each slot
joins its two terminals by a single edge. For neighboring cells this
edge straddles the boundary and is the only part of the slot that
leaves a cell.

Here are details ensuring a finite periodic layout. Reserve separate
rectangles for grids and small squares for internal terminal pairs.
For boundary terminals use separated notches away from corners,
matching the orders and coordinates on translated opposite sides.
Choose rational coordinates with ample separation. Grid exits extend
upwards from distinct columns. Give an internal pair four exits at the
side midpoints of its small square. After mesh refinement place its
terminals at $(0,0),(1,0)$ relative to the center. Route the first
west and north, the second east and south, shifting the south path
one step west just before the bottom side. At a boundary terminal
send one path inward and the other along the boundary then inward
to a different exit. Thus every interaction edge retains unit length.

In the connected complement of the rectangles, squares and notches,
join matched exits individually by simple rational rectilinear arcs.
One can detour around each obstacle with positive clearance, erasing
loops. Use short separate continuations at the exits and add bends
there to allow small independent displacements of the horizontal and
vertical tracks. Avoiding the finitely many coincidences of parallel
tracks and hits on bends or endpoints leaves only transverse pairwise
crossings. Refine by a sufficiently large even common multiple of
the denominators. This gives an odd number $B$ of sites along a side
and separates crossings from each other, bends and endpoints by more
than four steps. Expand the grids and fit the local terminal paths
as above. At each crossing lift one strand to layer one a step before
the crossing and lower it a step after. These modifications are disjoint.
The construction also justifies a terminating finite layout search.

Fill unused sites within each block by a forest of ferromagnetic trees
rooted at the used vertices. A breadth-first search from all used
vertices assigns one parent to each new site, closer to its root.
Set every other undesignated bond to zero. Each filler spin now has
a unique optimal value given the used spins, even at a free boundary.

\paragraph{Strict improvement.}
Group with each grid its paths, terminals and trees rooted on these
vertices. Measure energy differences in units of two. If no grid row
is monochromatic, at least $k+1$ horizontal edges disagree.
Making the entire group constant repairs these and costs at most $k$
on its incident slots. Otherwise choose a monochromatic row of sign
$s$. From each terminal of sign $-s$ continue both paths down their
distinct columns to this row. The resulting routes are edge-disjoint,
so for $t$ such terminals there are at least $2t$ disagreements.
Making the group constant $s$ repairs them at cost at most $t$. If
$t=0$ and the group is nonconstant, connectivity still gives a strict
gain. All comparisons hold against every exterior assignment, including
with missing slots.

Thus every minimizer is a copy and on copies the energy equals the
logical energy plus a constant. The same comparison excludes any
nonconstant group in an infinite ground configuration. A finite
improvement of a copy could be rounded on all touched groups, still
giving a strict improvement, which would descend to a finite logical
change. Conversely each finite logical improvement lifts to a finite
one. This proves the two bijections.

Reading a fixed grid spin inverts copying. Both maps are fixed
cellwise maps commuting with reversal, hence continuous on pairs
and inducing continuous maps on empirical laws with inverse on the
image. The added positive slot reads the required product and the
unit random input of Lemma~\ref{lem:machine} uses one slot. This
completes the slab assertions of Theorem~\ref{thm:degrees}.
\end{proof}

The odd torus and free square constructions both separate the occurrence
of a local pattern from its limiting frequency. The former uses a wall
forced by parity in a correlated environment. The latter controls every
radius through a repeated cell and free truncation. Neither reduction
gives an undecidability result for a fixed iid Gaussian bond law.

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}